\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage{url}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zn}{\Z/n\Z}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\word}[1]{\overline{#1}}
\newcommand{\cost}{\mathcal C}
\newcommand{\edges}{\mathcal E}
\newcommand{\rel}{\mathcal R}

\newcommand{\val}{\operatorname{val}}
\title[Four free metabelian Burnside groups]{Orders and derived subgroups of four free metabelian Burnside groups}
\author[A. R. Pessolano]{Aldo Roberto Pessolano}
\address{Reggio Calabria, Italy}
\thanks{ORCID 0009-0005-6539-2249.}
\date{}
\begin{document}

\begin{abstract}
Let \(M(2,n)\) be the free metabelian group of rank two and exponent
\(n\). We determine the orders for \(n=16,25,27,32\), obtaining
\(2^{374}\), \(5^{526}\), \(3^{888}\) and \(2^{2017}\), respectively,
and compute the cyclic factors of the derived subgroups. We reduce the power
laws to a finite system of linear relations on the horizontal edges
of the Cayley graph of \((\Zn)^2\). Matrix certificates establish the
decompositions, and a formal proof in Lean verifies the four
calculations from the defining presentations.
\end{abstract}
\maketitle

\section{Introduction}

Let \(F_2\) be free on \(x,y\) and \(F_2^n\) the subgroup generated
by all \(n\)th powers, where \(n\ge2\). The Burnside group
\(B=B(2,n)=F_2/F_2^n\) has largest metabelian quotient
\(M=M(2,n)=B/B''\). We write \mbox{\(G'=[G,G]\)} and \mbox{\(G''=(G')'\)}.
Thus \(M\) is the free metabelian group of rank two and exponent \(n\).
Write \(C_d=\Z/d\Z\), with superscripts denoting direct powers.
Since \(M/M'\simeq C_n^2\), Schreier's lemma gives finite
generation of \(M'\). This abelian group has exponent dividing
\(n\), so \(M'\) and hence \(M\) are finite.

Meier-Wunderli \cite{MW} treated prime exponents. For the first
three proper prime powers, Gupta and Tobin \cite{GT} obtained
\(|M(2,4)|=2^{10}\), Hermanns \cite{Hermanns} found
\(|M(2,8)|=2^{63}\), and Newman \cite[pp.~88--90]{Newman}
computed \(|M(2,9)|=3^{57}\), recording an earlier calculation
by Bachmuth and Mochizuki. We consider the next four integers
of the form \(p^k\) with \(p\) prime and \(k\ge2\).

\begin{theorem}\label{main}
For \(n=16,25,27,32\), the order of the free metabelian group
\(M(2,n)\) and the abelian group structure of its derived subgroup
are as follows.
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{ccl}
 n & |M(2,n)| & M(2,n)'\\ \hline
 16 & 2^{374} & C_2^{29}\times C_4^{50}\times C_8^{47}\times C_{16}^{24}\\
 25 & 5^{526} & C_5^{246}\times C_{25}^{138}\\
 27 & 3^{888} & C_3^{182}\times C_9^{179}\times C_{27}^{114}\\
 32 & 2^{2017} & C_2^{150}\times C_4^{96}\times C_8^{196}\times C_{16}^{163}\times C_{32}^{85}
\end{array}
\]
\end{theorem}

Will Chen's question about the orders of solvable Burnside groups
\cite{Chen} motivated this work. As noted in that discussion, the
finiteness of \(M(2,n)\) makes it a quotient of the restricted
Burnside group \(R(2,n)\), the largest finite quotient of \(B\).

\subsection*{Earlier estimates}
Newman \cite[p.~96]{Newman} showed that \(|M(2,16)|\) divides
\(2^{376}\). The exact order is one quarter of this bound.
For \(n=25\), Skopin's estimate for exponent \(p^2\)
\cite{Skopin83} gives the upper bound \(5^{710}\)
\cite[p.~4]{Barmak}. For \(n=32\), Barmak's bounds
\cite[Thm.~18 and Prop.~22]{Barmak} give
\(2^{329}\le |M(2,32)|\le 2^{4805}\).

For \(n=27\), Skopin \cite{Skopin87} studied the first 36 factors
of the lower central series, where \(\gamma_1(M)=M\) and
\(\gamma_{i+1}(M)=[\gamma_i(M),M]\). The bound \(3^{648}\)
reported in \cite[p.~4]{Barmak} applies to
\(M/\gamma_{37}(M)\). The full group has class 54 by the
rank-two class formula \(k(p-1)p^{k-1}\) for exponent \(p^k\).
The lower and upper bounds giving this formula are due to
Bachmuth, Heilbronn and Mochizuki \cite{BHM} and to Dark and
Newell \cite{DN}, respectively \cite[p.~88]{Newman}.

Skopin and Teterin \cite{ST} discuss computations with
transmetabelian groups of exponents 16, 25 and 27. The exact orders
and cyclic decompositions in Theorem~\ref{main} do not appear in
the works cited above. We have been unable to examine the historical
computational archives associated with \cite{ST}.

\subsection*{From powers to linear relations}
The directed Cayley graph of \(A=B/B'\simeq C_n^2\) with respect
to the images \(X,Y\) of \(x,y\) is a square grid on a torus, with
\(X\) horizontal and \(Y\) vertical. A word traces a path in this
graph. If its endpoint from the identity is \(g\), its \(n\)th
power traces \(n\) successive translates of the path by powers of
\(g\). This makes it possible to test the power law by summing
edge labels over these translates.

In testing the exponent of a metabelian group, Newman \cite[p.~92]{Newman}
uses collection to combine tests within one coset of the derived
subgroup. For example, if \(u,v\) belong to that subgroup and
\(a,u,v,au,av\) have trivial \(n\)th powers, then so does \(auv\).
Lemma~\ref{compression} also groups words by their image in the
abelianization. It gives an equivalence for additive path costs,
using one representative of each coset and a finite family of
Schreier loops.

Barmak \cite{Barmak} encodes the winding numbers of a word in
\(F_2'\) around the unit squares of the integer grid as coefficients
of a polynomial in \(\Z[X^{\pm1},Y^{\pm1}]\). The quotient of this
ring by the ideal generated by the polynomials of words in
\(F_2'\cap F_2^n\) has additive group \(M'\) \cite[p.~19]{Barmak}.
By weighting the coefficients using colorings, Barmak obtains
homomorphisms to products of cyclic groups. For instance, five
such coordinates separate the elements of \(M(2,4)'\)
\cite[Example~17]{Barmak}. Our dual certificate uses the same
separation principle with labels on oriented edges of the finite
Cayley graph. A loop there need only have exponent sums divisible
by \(n\), so it need not close in the integer grid.

Section~\ref{presentation} gives a Reidemeister--Schreier
presentation of \(M'\). A comparison around a unit square reduces
it to horizontal edges in Section~\ref{horizontal} for every \(n\ge2\).
Sections~\ref{certificate} and~\ref{verification} give a matrix
criterion for the cyclic factors and apply it to the four groups.
Appendix~\ref{arithmetic} justifies the packed arithmetic.

\section{A finite presentation by path costs}\label{presentation}

Write \(\word w\) for the image of \(w\in F_2\) in \(A\), called
its \emph{displacement}. We write \(A\) multiplicatively and its
coordinates in \(C_n^2\) additively. The coordinate map is given
by exponent sums modulo \(n\). Its inverse sends \((i,j)\) to
\(X^iY^j\), since \(X=\word x\) and \(Y=\word y\) commute and have
\(n\)th power one, and the two composites fix the generators.
The quotient map \(B\to M\) sends \(B'\) onto \(M'\) with kernel
\(B''\) on \(B'\). Hence
\begin{equation}\label{index}
 M'\simeq B'/B'',\qquad |M|=n^2 |B'/B''|.
\end{equation}

In the directed Cayley graph of \(A\), the edge \((t,z)\) goes
from \(t\) to \(t\word z\), for \(z\in\{x,y\}\). Let \(\edges\)
be the free abelian group on these edges. A labeling is a
homomorphism \(f:\edges\to T\), where \(T\) is an abelian group
written additively. Denote the cost of the path for \(w\) from
\(t\) by \(\cost_f(t,w)\). A step \(z\) from \(t\) contributes
\(f(t,z)\), and a step \(z^{-1}\) contributes
\(-f(t\word z^{-1},z)\). The sum is invariant under free
reduction. Omitting the subscript \(f\) when the labeling is fixed, we have the
cocycle identity and its power formula
\begin{align}
 \cost(t,uv)&=\cost(t,u)+\cost(t\word u,v),\label{cocycle}\\
 \cost(t,w^k)&=\sum_{j=0}^{k-1}\cost(t\word w^j,w)
       \qquad(k\geq 0).\label{power}
\end{align}
A function satisfying \eqref{cocycle} is determined by its values
on the positive edges, since the identity also gives its values
on the empty word and on inverse letters.

For the kernel of \(F_2\to A\) take the prefix-closed Schreier
transversal
\[
 s(X^iY^j)=x^iy^j,\qquad 0\le i,j<n.
\]
The corresponding Schreier generators of this kernel,
\(\ell(a,z)=s(a)z s(a\word z)^{-1}\), trace loops from \(1\).
In the Reidemeister--Schreier procedure one would rewrite all
translates of all \(n\)th powers. After abelianization, it suffices
to retain powers of transversal words and sums of translates of
the Schreier loops.

More explicitly, let \(\cost_{\mathrm{id}}\) denote the path cost for
the identity map of \(\edges\), so that the cost is the oriented
edge chain of the path. Define \(\rel\le\edges\) to be generated by
\begin{equation}\label{relations}
 \cost_{\mathrm{id}}(1,s(a)),\qquad \cost_{\mathrm{id}}(t,s(g)^n),\qquad
 \sum_{j=0}^{n-1}\cost_{\mathrm{id}}(tg^j,\ell(a,z))
\end{equation}
for \(a,t,g\in A\) and \(z\in\{x,y\}\). Put \(Q=\edges/\rel\).
A labeling annihilates \(\rel\) if \(\rel\subseteq\ker f\).
Since \(f\cost_{\mathrm{id}}=\cost_f\), this amounts to the vanishing
of the three families in \eqref{relations} with costs taken in \(T\).

\begin{lemma}\label{compression}
A labeling \(f:\edges\to T\) annihilates \(\rel\) if and only if
\[
 \cost(1,s(a))=0\quad(a\in A),\qquad
 \cost(t,w^n)=0\quad(t\in A,\ w\in F_2).
\]
\end{lemma}
\begin{proof}
Suppose \(f\) annihilates \(\rel\). Fix \(t,w\), put
\(g=\word w\), and sum over the translates occurring in \(w^n\).
The function
\[
 J(b,v)=\sum_{j=0}^{n-1}\cost(tg^jb,v)
\]
satisfies \eqref{cocycle} in \(b,v\). Close the path for \(v\)
from \(b\) into a loop by adjoining the section path to \(b\) and
the reverse section path from \(b\word v\). Its cost under \(J\) is
\[
 J(1,s(b))+J(b,v)-J(1,s(b\word v)).
\]
This expression still satisfies \eqref{cocycle}, since the section
terms at the joining vertex cancel. For \(v=z\in\{x,y\}\) it equals
\(J(1,\ell(b,z))\), which vanishes by the third family in
\eqref{relations}. It therefore vanishes for every \(v\).
Taking \(b=1\) and \(v=w\) gives
\[
 \cost(t,w^n)=J(1,w)=J(1,s(g))=\cost(t,s(g)^n)=0.
\]

Conversely, only the third family needs checking. Write
\(\ell=\ell(a,z)\). Since \(\word\ell=1\), both \(\ell s(g)\)
and \(s(g)\) have displacement \(g\). By \eqref{power},
\begin{align*}
 0&=\cost(t,(\ell s(g))^n)-\cost(t,s(g)^n)\\
  &=\sum_{j=0}^{n-1}
  \bigl(\cost(tg^j,\ell s(g))-\cost(tg^j,s(g))\bigr)
   =\sum_{j=0}^{n-1}\cost(tg^j,\ell).
 \qedhere
\end{align*}
\end{proof}

\begin{proposition}\label{bridge}
There is an isomorphism \(Q\simeq B'/B''\).
\end{proposition}
\begin{proof}
Put \(K=B'\) and write \(K_{\ab}=K/[K,K]\) additively.
For \(a\in A\) and \(w\in F_2\), let \(h(a,w)\) be the image
of \(s(a)w s(a\word w)^{-1}\) in \(B\). It lies in \(K\).
Label \((a,z)\) by the class in \(K_{\ab}\) of \(h(a,z)\),
the image of the Schreier generator \(\ell(a,z)\). This defines
\(\lambda:\edges\to K_{\ab}\). The identity
\[
 h(a,uv)=h(a,u)h(a\word u,v)
\]
and agreement on generators show that \(\cost_\lambda(a,w)\)
is the class of \(h(a,w)\). Both \(h(1,s(a))\) and \(h(a,w^n)\)
are trivial, so Lemma~\ref{compression} gives
\(\rel\subseteq\ker\lambda\). Every element of \(K\) is the
image of a word \(w\) of displacement \(1\), hence equals
\(h(1,w)\). Thus \(\lambda\) is surjective.

For the reverse inclusion, let \(f:\edges\to T\) annihilate
\(\rel\). To factor \(f\) through \(\lambda\), use the regular
wreath product of \(T\) by \(A\) with the acting component first,
\[
 (a,c)(b,d)=(ab,t\mapsto c(t)+d(ta)),\qquad c,d\in T^A.
\]
By \eqref{cocycle}, \(w\mapsto(\word w,\cost_f(\cdot,w))\) is
a homomorphism. The first component of the image of \(w^n\)
is \(1\) because \(A\) has exponent \(n\), and the second is
zero by Lemma~\ref{compression}. The map thus descends to \(B\).
On \(K\) it takes values in the base group \(T^A\). Evaluation
at \(1\) gives a homomorphism \(K\to T\), which induces
\(\rho:K_{\ab}\to T\). On each edge,
\[
 \rho\lambda(a,z)=\cost_f(1,s(a))+\cost_f(a,z)
             -\cost_f(1,s(a\word z))=f(a,z).
\]
Taking \(f\) to be the quotient map to \(Q\) gives
\(\ker\lambda\subseteq\rel\).
\end{proof}

\section{Reduction to horizontal edge relations}\label{horizontal}

Define the \emph{height} of \(t=X^iY^j\), with \(0\le i,j<n\),
to be \(j\). Write \(H(t)=\cost(t,x)\) for the horizontal label at \(t\).
For a displacement \(g=X^uY^v\), with \(0\le u,v<n\), set
\[
 L_g(t,w)=\sum_{j=0}^{n-1}\cost(tg^j,w),\qquad
 N_g^H(t)=\sum_{j=0}^{n-1} H(tg^j)=L_g(t,x).
\]
Since \(A\) is abelian, \(L_g\) satisfies \eqref{cocycle} for
each fixed \(g\). Put
\[
 \Delta_g^H(t)=N_g^H(tY)-N_g^H(t),\qquad
 P_g^H(t)=\sum_{i=0}^{u-1} N_g^H(tX^i).
\]
The first compares successive vertical translates. The second is
\(L_g(t,s(g))\) whenever the vertical labels vanish. In particular,
\(P_X^H(t)=N_X^H(t)\) is the cost of a full horizontal circuit.

\begin{lemma}[Path independence]\label{potential}
Assume that all vertical edge labels vanish and that
\(N_X^H(b)=0\) for every \(b\in A\). Fix \(g\in A\) and suppose
that \(N_g^H(bY)=N_g^H(b)\) for every \(b\in A\). Then for each
\(t\in A\), the value of \(L_g(t,w)\) depends only on the
displacement of \(w\). More explicitly,
\[
 L_g(t,w)=L_g(t,x^i)
 \quad\text{if }\word w=X^iY^j,\quad 0\le i,j<n.
\]
\end{lemma}
\begin{proof}
Fix \(t\). Define a potential by
\(\Phi(X^iY^j)=L_g(t,x^i)\) for \(0\le i,j<n\).
If \(b=X^iY^j\), then \(\Phi(bY)=\Phi(b)\) and
\[
 \Phi(bX)-\Phi(b)=N_g^H(tX^i)=N_g^H(tb).
\]
For \(i=n-1\) the first equality uses \(L_g(t,x^n)=0\),
since the horizontal circuit has zero cost at every translate
\(tg^j\). The second equality uses the assumed invariance under
\(Y\). Thus
\[
 \Phi(b)+L_g(tb,w)-\Phi(b\word w)
\]
vanishes for \(w=x,y\). It satisfies \eqref{cocycle} in \(b,w\)
and hence vanishes for all words. Taking \(b=1\) gives the formula.
\end{proof}

\begin{proposition}\label{flat}
A labeling annihilates \(\rel\) if and only if all vertical edge
labels vanish and the horizontal labels satisfy
\begin{align}
 H(X^i)&=0\quad(0\le i<n), & N_X^H(t)&=0 &&(t\in A),\label{bottom}\\
 \Delta_g^H(t)&=0, & P_g^H(t)&=0 &&(g,t\in A).\label{tests}
\end{align}
Every such labeling satisfies \(nH(t)=0\) for all \(t\in A\).
\end{proposition}

\begin{proof}
Suppose the labeling annihilates \(\rel\). By
Lemma~\ref{compression}, complete horizontal and vertical circuits
have cost zero from every vertex. Reducing the exponents modulo
\(n\) therefore gives \(\cost(1,x^iy^j)=0\) for all \(i,j\ge0\).
Increasing \(j\) by one shows that every vertical label vanishes.
Increasing \(i\) by one with \(j=0\) gives the bottom condition
in \eqref{bottom}.

Whenever \(\word w=g\), we have \(L_g(t,w)=\cost(t,w^n)=0\).
Taking \(w=s(g)\) gives \(P_g^H(t)=0\). To compare neighboring
heights put \(w_0=s((XY)^{-1}g)\). The words \(yxw_0\) and
\(xyw_0\) have displacement \(g\). From each translate of \(t\)
they follow opposite routes around a unit square and start the
common tail \(w_0\) at the same vertex. The tail costs cancel,
and the vertical edges contribute zero. Thus
\[
 0=L_g(t,yxw_0)-L_g(t,xyw_0)=N_g^H(tY)-N_g^H(t).
\]

Conversely, for any word \(w\) put \(g=\word w\). By
Lemma~\ref{potential} and \eqref{tests},
\[
 \cost(t,w^n)=L_g(t,w)=L_g(t,s(g))=P_g^H(t)=0.
\]
The section paths from \(1\) use only bottom and vertical edges,
so their costs also vanish. Lemma~\ref{compression} applies.

Finally, \(N_1^H(t)=nH(t)\) is independent of height by
\eqref{tests} and vanishes at height zero by \eqref{bottom}.
\end{proof}

Put \(S=\Zn\) and \(N=n^2\). Applied to the quotient map
\(\edges\to Q\), Proposition~\ref{flat} shows that the horizontal
edges generate \(Q\) and that \(nQ=0\). Thus \(Q\) is an
\(S\)-module. In fact, \eqref{bottom} and \eqref{tests} present
\(Q\simeq M'\) as a quotient of \(S^N\). To see completeness,
assign to each horizontal edge its generator in the module so
presented and to each vertical edge zero. By the converse in
Proposition~\ref{flat}, this assignment factors through \(Q\),
giving the inverse on generators. We retain all \(n\) bottom edges
as coordinates and impose their vanishing explicitly.

There are \(N^2\) pairs \((g,t)\) in \eqref{tests}. It is useful
to reduce the number of starting vertices and then the number
of displacements.

\begin{lemma}\label{short}
Assume that all vertical edge labels vanish and that the horizontal
circuit condition \(N_X^H(t)=0\) holds for every \(t\in A\).
Fix \(g=X^uY^v\), where \(0\le u,v<n\).
\begin{enumerate}
\item For \(v>0\), vanishing of \(\Delta_g^H\) at all vertices of
height less than \(v\) implies vanishing at every vertex.
For \(v=0\) this reduction gives no restriction on the height.
\item If \(\Delta_g^H(t)=0\) for all \(t\), then
\(P_g^H(t)=P_g^H(1)\) for all \(t\).
\item If both equations in \eqref{tests} hold for \(g\) at every
vertex, they hold for \(g^r\) at every vertex for each positive
integer \(r\) coprime to \(n\).
\end{enumerate}
\end{lemma}
\begin{proof}
Since \(g^n=1\), replacing \(t\) by \(tg\) cyclically permutes the
summands of \(L_g(t,w)\). For \(v>0\) and \(t\) of height \(j\),
the vertex \(tg^{-\lfloor j/v\rfloor}\) has height \(j\bmod v\).
The same translation takes \(tY\) to the vertical neighbor
\(tg^{-\lfloor j/v\rfloor}Y\) of that vertex.

For part~(2), \(s(g)s(t)\) and \(s(t)s(g)\) have the same
displacement. Applying Lemma~\ref{potential} at the origin and
expanding by \eqref{cocycle} gives
\[
 P_g^H(1)+L_g(g,s(t))=L_g(1,s(t))+P_g^H(t).
\]
The terms involving \(s(t)\) agree by the cyclic shift above.

Multiplication by \(r\) permutes the residues modulo \(n\).
Thus \(L_{g^r}(t,w)=L_g(t,w)\) for all \(t,w\). This
transfers the first equation in \eqref{tests}. For the second,
apply Lemma~\ref{potential} to \(s(g^r)\) and \(s(g)^r\) to get
\[
 P_{g^r}^H(t)=L_g(t,s(g^r))=L_g(t,s(g)^r)
            =\sum_{j=0}^{r-1}P_g^H(tg^j)=0.
 \qedhere
\]
\end{proof}

\section{Certifying the cyclic factors}\label{certificate}

A selection of relations can bound the orders of a proposed
generating family for \(Q\). Even if these bounds are attained
individually, there may still be relations among the generators.
To exclude them we seek a labeling satisfying the full presentation
and sending the generators to elements of the prescribed orders
in distinct coordinates.

Number the vertex \(X^iY^j\) and its outgoing horizontal edge by
\(\nu(X^iY^j)=i+nj\), where \(0\le i,j<n\). Let \(a\) be the column
whose entry \(a_{\nu(t)}\) is the class of the horizontal edge
at \(t\) in \(Q\). For any matrix
\(H\) with \(N\) rows over \(S\), write \(H(t)\) for its row of
index \(\nu(t)\), starting at zero. This gives horizontal labels
with values in a module of row vectors. Vertical labels are
understood to be zero.

Taking \(H=I\), the identity matrix, gives a formal basis vector
for each horizontal edge. A \emph{relation row} is the coefficient
vector obtained by substituting \(I\) for \(H\) on the left of
one of \eqref{bottom} or \eqref{tests}. For example,
\(\Delta_g^I(t)a=0\) in \(Q\). The \emph{dual test} for a matrix
\(F\) asks whether \(H=F\) satisfies all of \eqref{bottom}
and \eqref{tests}.

\begin{proposition}\label{criterion}
Let \(d_i\) be positive divisors of \(n\) for \(0\le i<N\),
and put \(D=\diag(d_i)\). Let \(R_0\) consist of \(N\) relation
rows, allowing repetitions. Suppose that \(W,V,U,F\) are
\(N\times N\) matrices over \(S\) satisfying
\begin{equation}\label{identities}
 VW=I,\qquad UR_0=DW,\qquad WF=\diag(n/d_i),
\end{equation}
and that \(F\) passes the dual test. Then
\[
 M'\simeq\prod_{i=0}^{N-1} C_{d_i},
 \qquad |M|=n^2\prod_{i=0}^{N-1}d_i .
\]
\end{proposition}
\begin{proof}
Set \(b=Wa\). Then \(a=Vb\), so the \(b_i\) generate \(Q\), and
\(Db=UR_0a=0\). This includes \(d_i=n\), since \(nQ=0\).
These identities give a well-defined surjection
\[
 \Psi:\prod_{i=0}^{N-1} C_{d_i}\longrightarrow Q,\qquad
 (z_i\bmod d_i)_i\longmapsto\sum_{i=0}^{N-1}z_i b_i .
\]
Addition modulo \(d_i\) is respected because \(d_i b_i=0\).
The dual test gives a homomorphism \(\phi:Q\to S^N\) sending \(a_i\) to row \(i\) of
\(F\). By the last identity in \eqref{identities},
\[
 (\phi\circ\Psi)((z_i\bmod d_i)_i)
       =\bigl((n/d_i)z_i\bmod n\bigr)_i .
\]
Each coordinate map is injective, since for \(0\le z_i<d_i\)
the integers \((n/d_i)z_i\) are distinct and lie in \([0,n)\).
Thus \(\Psi\) is an isomorphism. Proposition~\ref{bridge} and
\eqref{index} give the result.
\end{proof}

The identity \(UR_0=DW\) uses only the selected relations.
Requiring just \(R_0F=0\) on the dual side would leave open
whether \(\phi\) respects the omitted relations.

\subsection*{Constructing the certificates}
For the four prime-power exponents \(n=p^k\), we form a list of candidate
relations starting with the bottom edges. For each representative
\(g\) under powering by units modulo \(n\), we include
\(\Delta_g^I(t)\) and \(P_g^I(t)\) at one vertex of each orbit
under translation by \(g\). This choice of candidates affects the
search for a certificate only.

Elimination proceeds in levels \(d=1,p,\ldots,p^{k-1}\).
The divisibility condition concerns the residual row, not the
original candidate. It holds trivially for \(d=1\). A nonzero
residual row passes to the next level only if every entry is
divisible by \(pd\). Thus a residual row entering level \(d\)
is divisible by \(d\). To clear an earlier pivot with normalized
row \(W_j\), let \(\eta\) be the current entry in its column.
Since \(d_j\mid d\), subtracting \(\eta/d_j\) times the relation
\(d_jW_j\) subtracts \(\eta W_j\) and preserves divisibility by
\(d\). This applies also to pivots added since the last reduction.
Replaying the reductions in pivot order from the original candidate
reproduces these same residuals.

If the reduced row has an entry not divisible by \(pd\), take
the first such entry as pivot. Multiply by a unit to make the
pivot \(d\) modulo \(n\), then divide the least nonnegative
representatives by \(d\) to obtain \(W_i\) with pivot \(1\).
Set \(d_i=d\) and retain the original candidate as row \(i\) of
\(R_0\). Recording the same subtractions and unit scaling on the
coefficients of the retained relations expresses \(d_iW_i\) as
row \(i\) of \(UR_0\).

For each unused column append its coordinate vector to \(W\)
with \(d_i=n\), a zero row in \(U\), and a repeated bottom
relation in \(R_0\). Ordering the columns by their pivots makes \(W\) upper
unitriangular. Back substitution and column scaling give
\[
 V=W^{-1},\qquad F=V\diag(n/d_i).
\]
The dual test checks separately that \(F\) respects every relation.

\section{Verification of the four certificates}\label{verification}

For each \(n\) the data consist of the divisors \(d_i\), the four
matrices \(W,V,U,F\), and one integer code \(c\) for each row
of \(R_0\). To check that the rows are genuine relations, first
require \(0\le c<n+2N^2\). For \(c<n\) use the bottom relation
\(I(X^c)\). Otherwise decode
\[
 c=n+2\bigl(N\nu(g)+\nu(t)\bigr)+\epsilon,\qquad
 \epsilon\in\{0,1\}.
\]
Use \(\Delta_g^I(t)\) for \(\epsilon=0\) and \(P_g^I(t)\) for
\(\epsilon=1\). This reconstructs \(R_0\) without any record of
the elimination. Check that every \(d_i\) is a positive divisor
of \(n\) and compare the two sides of each identity in
\eqref{identities} entry by entry modulo \(n\).

For the dual test, check \(F(X^i)=0\) for \(0\le i<n\) and
\(N_X^F(t)=0\) at every vertex. The latter is also the power
relation for \(X\). The list of directions is obtained by scanning
vertices in numerical order, retaining each vertex not yet covered
by unit powers of earlier ones. For every \(b\in A\) the proof
checks a supplied pair \(g,r\) with \(g\) on the list, \(r>0\),
\(\gcd(r,n)=1\) and \(b=g^r\).

For each listed \(g=X^uY^v\), test \(\Delta_g^F(t)=0\) at the
starts of Lemma~\ref{short}(1), using every vertex if \(v=0\). For \(n=25,27,32\), test
\(P_g^F(1)=0\) and apply part~(2) of the lemma. For \(n=16\)
the certificate uses all \(n\) bottom starts \(X^i\) for the power
test. In this case vertical invariance of \(N_g^F\) gives vertical
invariance of \(P_g^F\) term by term. Part~(3) then extends both
tests to every displacement in all four cases. Table~\ref{sizes}
counts the comparisons for the listed directions, including the
identity.

\begin{table}[htbp]
\caption{Directions and numbers of starting vertices tested, summed
over the listed directions.}\label{sizes}
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rrrrr}
\hline
\(n\)& \(N\) & Directions & \(\Delta_g^F\) tests & \(P_g^F\) tests\\ \hline
16&256&46&3072&736\\
25&625&37&3625&37\\
27&729&53&6561&53\\
32&1024&94&16384&94\\ \hline
\end{tabular}
\end{table}

The reference proof in Lean 4.33.1 verifies the comparisons in
blocks by kernel reduction and proves coverage of the index ranges.
The supplement also includes a Lean 4.36.0 version. The four main
theorems depend only on propositional extensionality, classical
choice and quotient soundness. The programs that generated the
data are outside the formal proof.

\begin{table}[htbp]
\caption{Multiplicities \(m_j\) of the entries \(p^j\) in \(D\)
for \(n=p^k\). A dash indicates \(j>k\).}\label{diagonals}
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rrrrrrrr}
\hline
\(n\)&\(m_0\)&\(m_1\)&\(m_2\)&\(m_3\)&\(m_4\)&\(m_5\)&\(\sum_{j=0}^k j m_j\)\\ \hline
16&106&29&50&47&24&\textendash&366\\
25&241&246&138&\textendash&\textendash&\textendash&522\\
27&254&182&179&114&\textendash&\textendash&882\\
32&334&150&96&196&163&85&2007\\ \hline
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{main}]
For \(n=16,25,27,32\) the checks above verify \eqref{identities}
and the full dual test. Proposition~\ref{criterion} applied to
Table~\ref{diagonals} gives the stated derived subgroups upon
omitting the \(m_0\) trivial factors. Adding \(2k\) to the last
column, \(\log_p|M'|\), gives \(374,526,888,2017\), respectively.
\end{proof}

\subsection*{Data and independent checks}
The proofs, data and programs accompany this preprint at
\url{https://doi.org/10.5281/zenodo.25133198}. Independent C++ and
Python/NumPy checks enumerate every displacement. Two elimination
programs reproduce the four orders and the known orders for \(n=4,8,9\).

\appendix
\section{Arithmetic of the certificate checks}\label{arithmetic}

For an integer radix \(b\ge2\) and a nonnegative integer \(z\), put
\[
 [z]_i=\lfloor z/b^i\rfloor\bmod b,\qquad
 \val_\alpha(z)=\sum_{i=0}^{N-1}[z]_i\alpha_i .
\]
Here \(0\le i<N\) and \(n\alpha_i=0\) in an abelian group.
Examples are the generators of \(Q\) and the coordinate vectors in \(S^N\).

\begin{lemma}\label{carry}
Let \(c_j,z_j\) be nonnegative integers for \(0\le j<h\). If
\(T_i=\sum_{j=0}^{h-1} c_j[z_j]_i<b\) for \(0\le i<N\), then
\[
 \left[\sum_{j=0}^{h-1}c_jz_j\right]_i=T_i,\qquad
 \val_\alpha\left(\sum_{j=0}^{h-1}c_jz_j\right)
   =\sum_{j=0}^{h-1}c_j\val_\alpha(z_j).
\]
\end{lemma}
\begin{proof}
Put \(S_i=\sum_{j=0}^{h-1}c_j\lfloor z_j/b^i\rfloor\) for
\(0\le i\le N\). Euclidean division gives \(S_i=T_i+bS_{i+1}\)
for \(i<N\). Since \(0\le T_i<b\), induction gives
\(S_i=\lfloor S_0/b^i\rfloor\). Reducing modulo \(b\) gives the
first identity, and interchanging the two sums gives the second.
\end{proof}

For \(n=16\), take \(b=2^{16}\). Matrix coefficients occupy the
lowest four bits of each digit, so each dot product is at most
\(256\cdot15^2=57600<b\). Retaining these four bits reduces each
digit modulo 16 and preserves \(\val_\alpha\).

For \(n=25,27,32\), take \(b=2^{40}\). A shift and a mask
extract five-bit coefficients from the stored tables. Even the
bound \(1024\cdot31^2=984064\) for a dot product is well below
\(b\). In all four cases a sum defining \(N_g^H\) has entries at
most \(n(n-1)\) for input entries in \([0,n-1]\). A power sum
adds at most \(n-1\) such terms. In a difference, subtraction is
implemented by adding \(n-1\) copies of the subtracted term, so
the bound is \(n^2(n-1)\). These bounds allow Lemma~\ref{carry}
to be applied before reduction.

For the three larger exponents let \(\mu_m\) retain the lowest
\(m\) bits of each of the first \(N\) digits and clear all other
bits. The proposed quotient and reduced row are
\[
 q=\mu_{15}\bigl(\lfloor z\lceil 2^{25}/n\rceil/2^{25}\rfloor\bigr),
 \qquad r=\mu_5\bigl(\max(0,z-nq)\bigr).
\]
For the actual matrix entries the bounds \(N(n-1)^2/n\) on the
individual dot-product quotients are \(14400,18252,30752\),
respectively, all below \(2^{15}\).

Use \(r\) if \(z=r+nq\) as integers and keep \(z\) otherwise.
For \(n\in\{25,27,32\}\) the masks give
\[
 [r]_i+n[q]_i\le 31+32\cdot32767<2^{40}\qquad(0\le i<N).
\]
Thus in the equality case Lemma~\ref{carry} gives
\[
 \val_\alpha(z)=\val_\alpha(r)+n\val_\alpha(q)=\val_\alpha(r).
\]
This argument requires neither an error bound on \(q\) nor
canonical residues in \(r\).

\subsection*{Declaration of AI assistance}
Under the author's direction, OpenAI's \mbox{GPT-6.3 Astra} in
Codex performed most of the research, developed the proofs and
certificates, formalized the results in Lean, and drafted and revised
the paper. In a separate environment, ChatGPT reran both C++
elimination programs for all four exponents and independently
implemented and ran a Python/NumPy verifier. ChatGPT and Gemini
4 Neon provided mathematical and editorial reviews of both drafts.
The author takes responsibility for the published mathematical
statements, references, and decision to publish.

\bibliographystyle{amsplain}
\bibliography{references}

@article{MW,
 author={Meier-Wunderli, H.}, title={Metabelsche {Gruppen}},
 journal={Comment. Math. Helv.}, volume={25}, year={1951}, pages={1--10},
 doi={10.1007/BF02566442},
 note={\mbox{doi:10.1007/BF02566442}}}

@article{BHM,
 author={Bachmuth, S. and Heilbronn, H. A. and Mochizuki, H. Y.},
 title={{Burnside} metabelian groups}, journal={Proc. Roy. Soc. London Ser. A},
 volume={307}, year={1968}, pages={235--250}, doi={10.1098/rspa.1968.0187},
 note={\mbox{doi:10.1098/rspa.1968.0187}}}

@article{DN,
 author={Dark, R. S. and Newell, M. L.},
 title={On 2-generator metabelian groups of prime-power exponent},
 journal={Arch. Math. (Basel)}, volume={37}, year={1981}, pages={385--400},
 doi={10.1007/BF01234373},
 note={\mbox{doi:10.1007/BF01234373}}}

@article{GT,
 author={Gupta, N. D. and Tobin, S. J.},
 title={On certain groups with exponent four},
 journal={Math. Z.}, volume={102}, year={1967}, pages={216--226},
 doi={10.1007/BF01112439},
 note={\mbox{doi:10.1007/BF01112439}}}

@article{Hermanns,
 author={Hermanns, F.-J.}, title={Eine metabelsche {Gruppe} vom {Exponenten} 8},
 journal={Arch. Math. (Basel)}, volume={29}, year={1977}, pages={375--382},
 doi={10.1007/BF01220421},
 note={\mbox{doi:10.1007/BF01220421}}}

@article{Barmak,
 author={Barmak, Jonathan Ariel},
 title={Invariants for metabelian groups of prime power exponent, colorings, and stairs},
 journal={Canad. J. Math.}, volume={75}, number={1}, pages={267--297},
 year={2023}, doi={10.4153/S0008414X21000675},
 note={Pagination and numbering as cited refer to \url{arXiv:2003.04392}. \mbox{doi:10.4153/S0008414X21000675}}}

@misc{Chen,
 author={Chen, Will}, title={The orders of solvable {Burnside} groups},
 year={2024}, howpublished={MathOverflow, question 485088, December 31},
 note={\url{https://mathoverflow.net/q/485088}}}

@incollection{Newman,
 author={Newman, M. F.}, title={Metabelian groups of prime-power exponent},
 booktitle={Groups---Korea 1983}, series={Lecture Notes in Math.},
 volume={1098}, publisher={Springer}, address={Berlin}, pages={87--98},
 year={1984}, doi={10.1007/BFb0099666},
 note={\mbox{doi:10.1007/BFb0099666}}}

@article{Skopin83,
 author={Skopin, A. I.},
 title={Factors of the nilpotent series of certain metabelian groups of primary exponent},
 journal={J. Soviet Math.}, volume={30}, number={1}, pages={1887--1912},
 year={1985}, doi={10.1007/BF02105106},
 note={Russian original, Zap. Nauchn. Sem. LOMI \textbf{132} (1983), 129--163. \mbox{doi:10.1007/BF02105106}}}

@article{Skopin87,
 author={Skopin, A. I.},
 title={Investigation on the {BESM-6} computer of the structure of the nilpotent series for the metabelian 2-generated group of exponent 27},
 journal={J. Soviet Math.}, volume={52}, number={3}, pages={3185--3193},
 year={1990}, doi={10.1007/BF02342939},
 note={Russian original, Zap. Nauchn. Sem. LOMI \textbf{160} (1987), 247--256. \mbox{doi:10.1007/BF02342939}}}

@article{ST,
 author={Skopin, A. I. and Teterin, Yu. G.},
 title={Computer-based calculations for transmetabelian groups of exponent 16, 25, and 27},
 journal={J. Math. Sci. (New York)}, volume={95}, number={2}, pages={2144--2145},
 year={1999}, doi={10.1007/BF02169975},
 note={Russian original, Zap. Nauchn. Sem. POMI \textbf{236} (1997), 162--165. \mbox{doi:10.1007/BF02169975}}}
\end{document}